\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\hypersetup{pdftitle={Supersingular curves of genera seven and eight in every positive characteristic},pdfauthor={Christopher D. Long}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\F}{\mathbf F}
\newcommand{\A}{\mathcal A}
\newcommand{\M}{\mathcal M}
\newcommand{\ct}{\mathrm{ct}}
\newcommand{\ssg}{\mathrm{ss}}
\newcommand{\ord}{\mathrm{ord}}
\newcommand{\bA}{\mathbf A}
\newcommand{\bP}{\mathbf P}
\newcommand{\Z}{\mathbf Z}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Jac}{\operatorname{Jac}}
\newcommand{\tr}{\mathrm t}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{Supersingular curves of genera seven and eight\\in every positive characteristic}
\author{Christopher D. Long}
\date{31 December 2026}
\begin{document}
\maketitle
\begin{abstract}
For every prime \(p\), the supersingular locus of smooth curves over
\(\overline{\mathbf F}_p\) has a component of dimension two in genus seven
and a component of dimension one in genus eight. Both have generic
\(a\)-number one. We construct a supersingular formal family through a
product of elliptic curves and smooth a tree with those elliptic components.
The first-order equations determine a smoothing direction. At second order
the positions of the nodes enter through functions with a double pole at
collision. A finite calculation shows that these functions supply the
remaining parameters. It follows that every symmetric Newton polygon of
height \(2g\) and \(p\)-rank at least \(g-8\) occurs on a smooth curve
of genus \(g\), on a component of the expected codimension.
\end{abstract}

\section{The existence question}\label{sec:intro}

Fix a prime \(p\) and put \(k=\overline{\F}_p\). Curves are projective and
geometrically connected. A smooth curve is supersingular if all the
Newton slopes of its Jacobian are \(1/2\). Van der Geer asked which genera
occur in characteristic \(p\) and which Newton polygons occur on Jacobians
\cite[Questions 11.1 and 11.2]{vdG}. Oort conjectured that the union,
with multiplicities, of the slopes of any two smooth curves occurs on
a smooth curve. Taking repeated copies of a supersingular elliptic curve
would give supersingular curves in every genus
\cite[8.5.7--8.5.8]{OortQ}. See also \cite[Question 4.23]{PriesSurvey}.

Write \(\M_g\) for the moduli stack of smooth curves of genus \(g\ge2\),
\(\A_g\) for that of principally polarized abelian varieties and
\(\M_g^{\ssg}\) for the reduced supersingular locus in \(\M_g\).
For a curve over an algebraically closed extension \(K/k\) put
\(a(C)=\dim_K\operatorname{Hom}(\alpha_p,\Jac(C)[p])\), where
\(\alpha_p\) is the kernel of Frobenius on the additive group. The
\(a\)-number is zero exactly for ordinary Jacobians
\cite[Lemma 3.14]{PriesSurvey}.

\begin{theorem}\label{thm:main}
For every prime \(p\), the locus \(\M_7^{\ssg}\) has an irreducible component
of dimension two, and \(\M_8^{\ssg}\) has one of dimension one. On each
of these components the generic \(a\)-number is one. In each genus we may
prescribe the supersingular elliptic curves that occur as the components
of a tree in the closure of the resulting family.
\end{theorem}

The dimensions are the ones predicted by intersection in \(\A_g\).
For a symmetric Newton polygon \(\xi\) of height \(2g\), drawn with
nondecreasing slopes from \((0,0)\) to \((2g,g)\), put
\begin{equation}\label{eq:codim}
 c(\xi)=\sum_{j=1}^g\lceil\xi(j)\rceil,\qquad
 c_g=c(\ssg_g)=\frac{g(g+1)}2-\left\lfloor\frac{g^2}4\right\rfloor ,
\end{equation}
where \(\ssg_g\) has all slopes \(1/2\). We use Newton polygons with
integral breakpoints and slopes in \([0,1]\), with symmetry about slope
\(1/2\). The lattice count \(c(\xi)\) is the codimension of the Newton
stratum in \(\A_g\) \cite[Corollary 8.12]{CO}. The \(p\)-rank \(f\)
is the multiplicity of slope zero.

\begin{corollary}\label{cor:np}
For \(g\ge2\) and \(f\ge g-8\), every symmetric Newton polygon \(\xi\)
of height \(2g\) and \(p\)-rank \(f\) occurs on a smooth curve in every
positive characteristic. Its stratum in \(\M_g\) has a component of
codimension \(c(\xi)\), with generic \(a\)-number one if \(f<g\).
In particular Oort's conjecture on unions of slopes holds in total
genus at most eight.
\end{corollary}

\subsection{Earlier results}

In characteristic two, van der Geer and van der Vlugt constructed
supersingular curves of every positive genus even over \(\F_2\)
\cite[Theorem 3.5]{vdGvdV}. In genus seven, Li, Mantovan, Pries and Tang
obtained existence for all sufficiently large primes
\(p\equiv2\bmod 3\) \cite[Theorem 1.2]{LMPT}. Booher and Pries
determined the primes obtained from abelian covers of the line branched
at three points in genera five through ten. Their sets of primes have
densities \(3/4\) in genus seven and \(1023/1024\) in genus eight
\cite[Corollary 1.1 and Theorem 6.1]{BP}. These densities concern that
class of covers. See also Schmidt \cite[Corollaries 1.8 and 1.9]{Schmidt}
for further constructions.

Kudo, Harashita and Senda proved existence in genus four in every
characteristic \cite[Corollary 1.2]{KHS}. For the dimension in genus four see
Harashita \cite[Corollary 4.4]{Har} and, in characteristic two,
Dragutinovi\'c \cite[Theorem 3.6]{Drag}. Pries gave a dimension
argument for existence and proved the occurrence of all polygons with
\(f\ge g-4\) \cite[Theorems 1.1 and 4.3]{PriesCases}. Ray's preprint
\cite[Theorems 1.1 and 1.2]{Ray} proves existence in genera five and six
with a component of dimension at least three, and amalgamation in total
genus at most five. Kudo recently obtained genus five with a prescribed
supersingular elliptic quotient of degree two in odd characteristic
\cite[Theorem 1.1]{Kudo}.

\subsection{The argument}

At a product of elliptic curves the fibre of the compact-type Torelli
map contains the choices of attachment points. This prevents a direct
dimension count from proving that a component leaves the boundary.
We use those choices to solve equations. Our starting point, like
Ray's, is a superspecial product and a flag. Ray uses polarized
isogenies in the sense of Li and Oort \cite{LO} to constrain the
decomposable members of a family. Here a Hermitian flag specifies a
smooth formal subscheme of \(\A_g\). Its tangent equations first select
the relative rates at which the nodes smooth. The equations left over
at the next order involve differences of marks on the intervening
elliptic curves. A collision calculation makes them solvable even
in characteristic two.

The count is tight in genus eight. A path gives eight diagonal
coordinates and seven edge coordinates. Reserving one direction for
smoothing leaves at most fourteen parameters to meet twenty conditions.
The six interior elliptic curves each carry two marks, giving six more
parameters. The determinant in \eqref{eq:det8} tests whether they suffice.

We include \(2\le n\le6\) in the same tables for
Corollary~\ref{cor:np}. The number \(3n-3-c_n\) is positive
through genus eight and drops to \(-1\) in genus nine.

\section{A supersingular family at a product}\label{sec:display}

We work with identified special fibres, or equivalently with completed
local rings of \'etale charts of the moduli stacks. In particular we do
not take invariants under the automorphisms of a product. In dimension
\(n\), indices run from \(0\) to \(n-1\). Write \(\bar x=x^p\) on
\(\F_{p^2}\) and \(J=(\delta_{i+j,n-1})\).

Let \(A=\prod_{a=0}^{n-1} E_a\) with the product principal polarization,
where each \(E_a\) is a supersingular elliptic curve. Such curves exist
for every \(p\), as recalled in \cite[\S3.1]{PriesSurvey}. Denote by
\(S_n\) the space of symmetric \(n\)-by-\(n\) matrices over \(k\).

\begin{lemma}\label{lem:chart}
There are symmetric parameters \(Z=(Z_{ab})\) at \(A\) in \(\A_n\)
with the following properties.
\begin{enumerate}
\item For any partition of the factors, the product of the deformation
spaces of the blocks is given by setting the entries between distinct
blocks to zero. The remaining coordinates are the corresponding block
coordinates.
\item At every geometric point of the spectrum of the completed ring,
the \(a\)-number is \(n-\rk Z\).
\end{enumerate}
\end{lemma}

\begin{proof}
Use covariant Dieudonn\'e theory as in \cite[(1.4), (1.9)--(1.15)]{Oort}.
Write \(\sigma\) for Witt Frobenius. On each factor choose a symplectic
basis \(X,Y\) with \(FX=Y\) and \(FY=-pX\). To see the normalization,
on the height-two module \(P\) the reduction of \(F\) has rank one
and square zero, so \(F^2P=pP\) by the determinant valuation.
The invertible \(\sigma^2\)-linear operator \(-F^2/p\) admits a
\(W(k)\)-basis of fixed vectors. Modulo \(p\), the induced map of
the projective line has degree \(p^2\) and zero differential, so its
\(p^2+1\) fixed points are simple. Rescale vectors on two distinct
fixed lines to be fixed. Lifting this basis one digit at a time
requires only solving \(x^{p^2}-x=b\) over \(k\). Take a fixed \(X\) outside the kernel of
\(F\) modulo \(p\) and put \(Y=FX\). The unit
\(\langle X,Y\rangle\) is fixed by \(\sigma\), since
\(\langle FX,FY\rangle=p\sigma\langle X,Y\rangle\).
Rescale \(X\) by a unit of \(W(\F_{p^2})\) using the surjective norm
to \(\Z_p^\times\). Surjectivity follows from the finite-field norm
and, at every lifting step, the finite-field trace.

Write \([Z]\) for entrywise Teichm\"uller representatives. In the order
of all \(X\)'s followed by all \(Y\)'s the display deformation has
\(F\)-matrix
\begin{equation}\label{eq:Z}
 \begin{pmatrix}[Z]&-pI\\ I&0\end{pmatrix}.
\end{equation}
Here and below the columns give the images of basis vectors.
In the display matrix for \(F\) on the \(X\)'s and \(V^{-1}\) on the
\(Y\)'s the last \(n\) columns are divided by \(p\) in this formula.
This is the shear of \cite[\S2.2, (86)]{Zink} and
\cite[(1.12)--(1.15)]{Oort}. Symmetry of \(Z\) preserves the
symplectic pairing.

First use \eqref{eq:Z} over the Artinian quotients
of \(k[[Z]]\). The special fibre and its dual are connected, so over
these quotients the equivalence for nilpotent displays and its
compatibility with duality apply
\cite[Proposition 2.1, Remark 2.3 and Theorem 5.1]{Lau}.
The symplectic form identifies the display with its dual and lifts
the given quasi-polarization. By Serre--Tate theory this lifts the
polarization homomorphism. It is a principal polarization since this
can be checked on geometric fibres.

The deformation is universal. In a display \((P,Q,F,F_1)\) the operator \(F\)
induces a semilinear map on \(P/Q\), since \(FQ\subset pP\subset Q\).
In the basis given by the \(X\)'s its matrix is \(Z\).
Its special value is zero, so its first variation is unchanged by
a basis change trivial on the special fibre. This detects every
first-order parameter. The target is formally smooth of dimension
\(n(n+1)/2\) \cite[Theorem 2.7 and Corollary 2.12]{CO}, proving
the assertion about coordinates. Block sums give the first property.

We explain why the computation also applies away from the closed
point of \(\Spec k[[Z]]\). Take the abelian scheme from an \'etale
chart and its display by the base-change compatible functor of
\cite[Proposition 2.1]{Lau}. Its reductions agree compatibly with the
displays just constructed. Thus the same matrix describes this display
over the complete ring, since \(W(k[[Z]])\) is the inverse limit of
the Witt rings of the Artinian quotients and the display modules are
finite projective. Base change to a geometric point gives the
Dieudonn\'e module there. Over a perfect field \(Q=VP\) and
\(a=\dim P/(FP+VP)\) \cite[(1.4)]{Oort}, proving the second property.
\end{proof}

An ordered basis \(w_0,\ldots,w_{n-1}\) of \(\F_{p^2}^n\), written
as columns, will be called self-dual if its flag is self-dual for the
standard Hermitian form, that is,
\begin{equation}\label{eq:flag}
 \bar w_i^{\,\tr}w_j=0 \quad\text{for } i+j<n-1.
\end{equation}
Define the surjective linear map
\begin{equation}\label{eq:L}
 L:S_n\longrightarrow k^{c_n},\qquad
 L(Z)=(w_i^{\tr}Zw_j)_{\,0\le i\le j,\ i+j<n}.
\end{equation}
Indeed these are distinct symmetric entries after an invertible
congruence. Counting by rows gives \(c_n\) entries.

\begin{lemma}\label{lem:branch}
For each such flag the completed ring at \(A\) has a smooth closed
formal subscheme of codimension \(c_n\) given by equations
\begin{equation}\label{eq:branch}
 \Phi(Z)=L(Z)+\text{terms of degree at least two}=0 .
\end{equation}
Every geometric fibre of the associated abelian scheme over the
spectrum of this quotient is supersingular.
\end{lemma}

\begin{proof}
An upper triangular change of the ordered basis leaves the span of
the equations in \eqref{eq:L} unchanged. It can make the Hermitian
Gram matrix equal to \(J\). Pair the first vector with a multiple of
the last having pairing one. Add a multiple of the first to the last
to kill its norm, using the trace map. Subtract multiples of the first
from the intervening vectors to put them in the orthogonal complement
of the pair. Repeat, using the norm map on a final line.

Lift the conjugate of this normalized basis to a matrix \(B\) over
\(W(\F_{p^2})\) with \(B^{\tr}\sigma B=J\). Indeed at each step
right multiplication by \(I+p^m U\), \(m\ge1\), corrects the error
modulo \(p^{m+1}\) by \(p^m(U^{\tr}J+J\bar U)\). This linear map
onto Hermitian matrices is surjective by choosing the entries on one
side of the diagonal and using the trace on the diagonal. This also
works at \(p=2\).

Change the \(X\)-basis by \(B\) and the \(Y\)-basis by
\(B^{-\tr}=\sigma(B)J\). Applying the same symmetric shear with
parameters \(T\) in this symplectic basis gives the \(F\)-matrix
\begin{equation}\label{eq:T}
 \begin{pmatrix}[T]J&-pJ\\ J&0\end{pmatrix}.
\end{equation}
Set \(T_{ij}=0\) for \(i+j\ge n-1\). In \eqref{eq:T}, at any geometric point the
first \(r\) new \(X\)'s and the last \(r\) new \(Y\)'s span an
\(F\)-stable subspace of the isocrystal, for \(1\le r\le n\).
Indeed column \(i\) of \([T]J\) is supported in rows \(<i\).
On each successive plane \(F\) takes the two basis vectors to the
second and to \(-p\) times the first. Both slopes are \(1/2\).

The parameters \(T\) are again coordinates, as in
Lemma~\ref{lem:chart}. With \(B_0=B\bmod p\), the first variation
on \(P/Q\) gives \(TJ=B_0^{-1}Z\bar B_0\) to first order, or
\(Z=B_0 T B_0^{\tr}\). The columns of \(B_0^{-\tr}\) are the
normalized \(w_i\)'s in reverse order. Thus the zero entries imposed
on \(T\) give exactly \eqref{eq:L} to first order, up to invertible
row operations. We use no higher-order linearity of this change of
coordinates.
\end{proof}

The smoothness in Lemma~\ref{lem:branch} refers to the chosen
formal subscheme. For comparison, see Pieper's description of the
formal components in dimension three \cite[Corollary 3.6]{Pieper}
and Harashita's tangent calculation for global components in
dimension four \cite[Theorem 4.3]{Har}, both in odd characteristic.

\section{The second-order terms of the Torelli map}\label{sec:tree}

Glue the \(E_a\)'s along a tree \(\Gamma\) at distinct marks
to obtain \(C_0\) with polarized Jacobian \(A\). Write \(q_e\)
for the node parameter of edge \(e\). Keeping all components
identified, let \(U\) parametrize the marks modulo translations.
At vertex \(b\) of degree \(d_b\) fix one mark at zero and vary the
others, distinct and nonzero. Thus \(\dim U=\sum_b(d_b-1)=n-2\).

Pull \(Z\) back by the Torelli map \(\M_n^{\ct}\to\A_n\) on curves of
compact type. For complex analogues of the path calculation see
Hu and Norton \cite[Proposition 3.4]{HN} and, for elliptic trees in the
hyperelliptic locus, Shepherd-Barron \cite[Theorem 14.5]{SB}.

\begin{lemma}\label{lem:edge}
The entries \(Z_{aa}\) and \(Z_{ab}\) for edges \(ab\), together with
lifts of local parameters of \(U\), are a regular system of parameters
at \(C_0\). Each \(Z_{ac}\), \(a\ne c\), is divisible by the product
of the \(q_e\) along the path from \(a\) to \(c\). For an edge \(ab\),
\(Z_{ab}/q_{ab}\) is a unit.
\end{lemma}

\begin{proof}
The node parameters are independent, with local models \(xy=q_e\).
Setting all of them to zero leaves the deformations of the marked
components \cite[Proposition 1.5]{DM},
\cite[\S2, Theorem 2.7]{Kn}. If a node persists, the polarized
Jacobian splits into the two blocks on its sides by normalization
at the node. This product description holds in families, since line
bundles of multidegree zero glue uniquely up to isomorphism and the
canonical polarization is the product. See
\cite[\S3]{LandProper}. By Lemma~\ref{lem:chart} each entry across
the cut vanishes. Divisibility by each of the distinct parameters
gives divisibility by their product.

We recall why the compact-type Torelli map in genus two is \'etale
at a pair of elliptic curves, including in characteristic two.
The map is proper \cite[Theorem 4.1]{LandProper}. A theta divisor on
a genus-two Jacobian is a translate of the curve. On a polarized
product of elliptic curves it is the union of the two factors up to
translation. In either case the divisor is unique up to translation,
and its differences generate the abelian surface. Thus any polarized
isomorphism between two such Jacobians comes from a unique
isomorphism of the curves. Indeed, translate one divisor onto
the other and restrict the map. Its action on differences gives
the given homomorphism, and a translation preserving the divisor is
trivial by principality. In particular the map is representable and
quasi-finite, hence finite.

Over smooth curves its codifferential is multiplication
\(\Sym^2 H^0(C,\omega_C)\to H^0(C,\omega_C^{\otimes 2})\)
\cite[Theorem 4.3]{LandInf}. This is an isomorphism in genus two,
since both spaces have dimension three and the ratio of two
independent differentials is nonconstant. On an integral \'etale
chart of the target meeting the image, every component of the finite
source has dimension three, dominates the chart and is generically
\'etale. The nodal locus has dimension two. The geometric fibre
description thus gives degree one. The chart is normal and the
source is smooth, so the finite map is an isomorphism there.

Now leave only the edge \(ab\) free to smooth. After forgetting
the other marks on its two components, the block for \(a,b\) is
the Jacobian of the resulting genus-two curve. Forgetting the marks
is smooth here and leaves the node parameter unchanged up to a unit.
By genus-two Torelli, \(Z_{ab}\) cuts the product simply.
This proves the unit assertion also in the full deformation ring.
On the stratum of persistent nodes the \(Z_{aa}\) are the independent
elliptic deformation parameters. What remains is exactly \(U\).
\end{proof}

For a path \(a,b,c\) of length two consider the function
\begin{equation}\label{eq:collision}
 f_{abc}=\left.\frac{Z_{ac}}{Z_{ab}Z_{bc}}\right|_U .
\end{equation}
Here the division is made before restriction, as allowed by
Lemma~\ref{lem:edge}.

\begin{lemma}\label{lem:double}
The function \(f_{abc}\) depends only on the difference of the two
attachment points on \(E_b\) belonging to \(a\) and \(c\). As a
function on \(E_b\) it has just one pole, of order two at zero. In
particular \(E_b\setminus\{0\}\to\bA^1\) given by this function is
finite and surjective.
\end{lemma}

\begin{proof}
We first explain the meaning of \eqref{eq:collision} as a regular
function as the marks vary. The Jacobian along \(U\) is the constant
product with its identification. The parameters at \(A\) can therefore
be pulled back to each finite infinitesimal neighbourhood along the
marked stratum over \(U\). Equivalently one lifts to an \'etale
chart at \(A\) using this identification and formal \'etaleness.
Only the second neighbourhood is needed. The coefficient of
\(q_{ab}q_{bc}\) in \(Z_{ac}\) along \(U\) is a section of the
tensor product of the two node conormal lines. The linear terms of
\(Z_{ab},Z_{bc}\) trivialize those lines. Thus the quotient is
regular, independent of the local equations, and agrees on the
overlaps of the charts. Keeping all other nodes closed and forgetting
the extra marks reduces the computation to a three-component chain.
Translations on an elliptic component act trivially on its Jacobian.
This proves the dependence on just the difference, and regularity
away from coincidence.

Let the two marks on \(E_b\) come together. Stabilization inserts
a rational component to which \(E_a,E_b,E_c\) are attached at three
distinct points. In the deformation ring of this new curve let
\(x,y,z\) smooth the nodes leading to \(E_a,E_b,E_c\), respectively.
The product argument of Lemma~\ref{lem:edge} gives
\[
 Z_{ab}=xy\,u_{ab},\qquad Z_{bc}=yz\,u_{bc},\qquad
 Z_{ac}=xz\,u_{ac}.
\]
All three \(u\)'s are units. For instance set \(y=0\), split off
\(E_b\) and forget the mark of that node on the rational component.
The two-pointed rational bridge contracts to a node with parameter
\(xz\) up to a unit. This is the local equation of the universal curve
over the forgetful map \cite[Corollary 2.6 and proof of Theorem 2.7,
p.~179]{Kn}. The genus-two calculation in Lemma~\ref{lem:edge}
proves the assertion for \(u_{ac}\). Setting \(z=0\) or \(x=0\)
gives the other two cases.

On the family with the outer nodes closed, \(y\) vanishes simply
at the collision. Indeed fix one section at the origin of \(E_b\)
and let the other run through it with a local parameter \(t\).
Blowing up their intersection separates the sections and gives
the local equation \(uv=t\) at the new node. Thus on the punctured
family the ratio in \eqref{eq:collision} is a unit times \(y^{-2}\).
This proves the pole assertion. The induced nonconstant map to
\(\bP^1\) is finite and onto, and removing the inverse image of
infinity gives the result.
\end{proof}

We will also use a vertex with three marks. Modulo translation
their configuration space has dimension two. Every nonzero linear
combination of the three pair functions in Lemma~\ref{lem:double}
takes every finite value there, with all fibres of pure dimension one.
For one nonzero coefficient this follows by varying the pair and then
choosing the unused mark. For at least two, fix the other two marks
distinct and vary the mark common to two nonzero terms. The resulting
function has poles at both excluded positions, with no cancellation.
This proves surjectivity. Purity follows because a fibre is a
nonempty principal divisor on a smooth irreducible surface.

\section{Smoothing from a matrix}\label{sec:lift}

Let \(E^{ac}\) have entries one in positions \(ac,ca\) and zero
elsewhere, with just one entry for \(a=c\). In \(S_n\) let \(H\) be
the span of the diagonal and edge matrices. Enlarge \(H\) to \(H_2\)
by adjoining the \(E^{ac}\) for distance-two pairs whose middle vertex
has degree two. Adjoining all distance-two pairs to \(H\) gives \(H_*\).

\begin{proposition}\label{prop:lift}
Suppose \(\Gamma\) is a path or a tree with one trivalent vertex
and all other degrees at most two. Assume there are a self-dual
flag and \(M\in H\) such that
\begin{align}
 L(M)&=0,\qquad \rk M=n-1,\qquad
 M_{ab}\ne0\quad\text{on every edge},\label{eq:matrix}\\
 L(H_*)&=k^{c_n},\qquad \dim L(H_2)\ge c_n-1 .\label{eq:rank}
\end{align}
Then \(\M_n^{\ssg}\) has a component of dimension \(3n-3-c_n\)
with generic \(a\)-number one. Its closure in \(\M_n^{\ct}\)
contains a tree of shape \(\Gamma\) on the prescribed \(E_a\)'s.
\end{proposition}

\begin{proof}
Choose one edge \(e\) and scale \(M\) to have \(M_e=1\).
Put \(s=Z_e\). Denote projection to the diagonal and edges by a
subscript \(H\). Introduce \(V\in H\) with \(V_e=0\) and substitute
\begin{equation}\label{eq:sub}
 Z_H=sM+s^2V .
\end{equation}
By Lemma~\ref{lem:edge}, \(Z_{ac}\) is divisible by \(s^d\) for a
path of length \(d\) after this substitution. Thus
\(Z=sM+O(s^2)\). In \eqref{eq:branch} the linear term on \(M\)
vanishes, so we may divide by \(s^2\). Put \(c=c_n\). The \(c\)
divided equations at \(s=0\) are
\begin{equation}\label{eq:reduction}
 L(V)+B(M)+
 \sum_{a-b-d} M_{ab}M_{bd} f_{abd}\,L(E^{ad})=0 ,
\end{equation}
where each unoriented path of length two occurs once and \(B(M)\)
is the degree-two term of \(\Phi\) evaluated at \(M\).
In particular \(B(M)\) is independent of the attachment points.
The divisibilities show that no longer path contributes.

\smallskip\noindent\emph{Solving on the exceptional divisor.}
Equation \eqref{eq:reduction} is defined on
\(\bA^{2n-2}\times U\). Omitting the \(e\)-coordinate of \(V\)
does not change its image under \(L\), since \(M_e=1\) and \(L(M)=0\).
Write \(r=\dim L(H_2)\). At every bivalent vertex the single
function \(f\) is an independent finite surjective parameter by
Lemma~\ref{lem:double}, and its multiplier in \eqref{eq:reduction}
is nonzero. First project the equation modulo \(L(H_2)\). If \(r<c\)
there is one equation, and by \eqref{eq:rank} it is a nonzero
combination of the three functions at the trivalent vertex plus a
constant. Its zero set is nonempty of pure codimension one by the
end of Section~\ref{sec:tree}. If \(r=c\) there is no such condition.

After fixing any permitted trivalent configuration, the remaining
equations in \(V\) and the bivalent function values are affine linear
of rank \(r\) and consistent. Pulling back by the product of the
finite surjective maps at the bivalent vertices gives nonempty
fibres of the same dimension. Hence the solution set of
\eqref{eq:reduction} is nonempty and has codimension at least \(c\).
It is cut out by \(c\) equations, so every component has codimension
exactly \(c\). This reasoning allows multiple roots.

\smallskip\noindent\emph{Lifting and computing the dimension.}
Choose a closed solution \((V^0,u^0)\) and form the curve \(C_0\)
at \(u^0\). Let \(R\) be its completed deformation ring, with
coordinates \(Z_H,u\) from Lemma~\ref{lem:edge}, where the \(u\)'s
are centered at \(u^0\). Adjoin the \(2n-2\) variables \(V\) to
\(R\), impose \eqref{eq:sub} away from coordinate \(e\), and complete
at the chosen point above \(C_0\). The result is the regular ring
\[
 D=k[[s,V-V^0,u]],\qquad \dim D=3n-3.
\]
Let \(G=\Phi(Z)/s^2\) in this ring. The dimension just computed gives
\(\operatorname{ht}(G,s)=c+1\). In the Cohen--Macaulay ring \(D\)
the \(c\) entries of \(G\), followed by \(s\), form a regular sequence.
Consequently every minimal prime \(\mathfrak q\) of \((G)\) has height
\(c\) and avoids \(s\). All edge parameters are \(s\) times units.
A minor of size \(n-1\) of \(Z\) is \(s^{n-1}\) times a unit by
\eqref{eq:matrix}. At \(\mathfrak q\) the curve is smooth and its
Jacobian is supersingular by Lemma~\ref{lem:branch}. Its \(a\)-number
is at most one by Lemma~\ref{lem:chart}, hence one since it is
supersingular of positive dimension.

We compare with the full supersingular locus. In \(P=k[[Z]]\)
let \(I\) be the extension of its reduced ideal from an \'etale
chart. Since \(P/(\Phi)\) is reduced, Lemma~\ref{lem:branch} gives
\(I\subset(\Phi)\). Put \(\mathfrak b=\mathfrak q\cap P\),
using contraction along the Torelli map. At \(a=1\) the supersingular
locus in \(\A_n\) is smooth of codimension \(c\) by Oort
\cite[(3.3)--(3.5)]{Oort}, a fact one can check at closed points.
Completion of the finite-type chart is a regular morphism by excellence.
Thus \(P_{\mathfrak b}/I_{\mathfrak b}\) is regular and
\(I_{\mathfrak b}\) has height \(c\) by flat base change of a local
regular sequence. It is prime, contained in the prime
\((\Phi)_{\mathfrak b}\) of the same height, so they agree.

On compatible \'etale charts, let \(R_0\) be the local curve moduli
ring before completion. For
\(\mathfrak p=\mathfrak q\cap R_0\) the map
\((R_0)_{\mathfrak p}\to D_{\mathfrak q}\) is faithfully flat.
Indeed both completion steps are flat and adjoining \(V\) with
\eqref{eq:sub} is an isomorphism after inverting \(s\), before the
second completion. In \(D_{\mathfrak q}\) the pullback of the
supersingular ideal is \((G)\), by the preceding paragraph and
invertibility of \(s\). The \(c\) local equations on the abelian
chart therefore pull back to a system of parameters in the
\(c\)-dimensional regular local ring \(D_{\mathfrak q}\).
By faithful flatness they form a regular sequence downstairs too,
and the quotient is zero-dimensional by going down. Thus
\(\mathfrak p\) is a generic point of codimension \(c\) of the
inverse image in curve moduli, with smooth curve specializing to \(C_0\).
\end{proof}

\section{The flags and matrices}\label{sec:certs}

We now verify the two hypotheses of Proposition~\ref{prop:lift}.
For a slice through \(S_n\) spanned by some \(E^{ab}\), the matrix
of \(L\) is particularly simple. Let \(W\) have rows \(w_i^\tr\).
In lexicographic order of the pairs \(i\le j,\ i+j<n\), its column
for \(ab\), \(a\le b\), has entries
\begin{equation}\label{eq:columns}
 W_{ia}W_{jb}+\mathbf 1_{a\ne b} W_{ib}W_{ja}.
\end{equation}
There is no factor of two on a diagonal column.

\subsection{Paths in odd characteristic}

Use the path \(0,1,\ldots,n-1\). In an auxiliary space with basis
\(e_0,\ldots,e_{n-1}\), take the Hermitian form
\(h(x,y)=\bar x^{\,\tr}G y\) with
\begin{equation}\label{eq:moment}
 G_{ij}=\sigma^i(\mu_{i+j}),\qquad \mu_j=0\ \text{for }j\ge n ,
\end{equation}
where \(\sigma\) now acts as conjugation on \(\F_{p^2}\).
The even moments lie in \(\F_p\), which makes \(G\) Hermitian.
The conjugate-linear shift
\(N e_i=e_{i+1}\) for \(i<n-1\), \(Ne_{n-1}=0\), gives a
symmetric bilinear form
\[
 m(x,y)=h(Nx,y).
\]
Indeed \(m(e_i,e_j)=\sigma^{i+1}(\mu_{i+j+1})\), and if \(i,j\)
have different parity this moment is fixed under conjugation.

Write \(D_a\) for the leading principal minor of size \(a+1\) of \(G\).
Assume for now that all \(D_a\) are nonzero. Orthogonalize in the
given order and scale to norm one using the finite-field norm. Write \(v_a\) for the resulting vectors and take \(M\) to be
the matrix of \(m\) in this orthonormal basis. It has rank \(n-1\).
For \(a<n-1\), \(Nv_a\) lies in the span of \(v_0,\ldots,v_{a+1}\)
and has nonzero coefficient at \(v_{a+1}\). By symmetry \(M\)
is tridiagonal with every edge nonzero. Take \(w_i\) to be the
coordinates of \(e_{n-1-i}\) in the \(v\)-basis. Reversing the
order makes \eqref{eq:flag} follow from the vanishing of moments
of index at least \(n\). For \(m\) the moment
index is \(2n-1-i-j\), at least \(n\) when \(i+j<n\), giving
\(L(M)=0\).

To check the remaining rank, we may replace \(W\) by the matrix
\begin{equation}\label{eq:border}
 \widetilde W_{ia}=
  \det G[\,0,\ldots,a\mid 0,\ldots,a-1,n-1-i\,],
\end{equation}
where the lists give the rows and columns in order, and a repeated
column gives zero. In fact, as a linear functional of the final
vector \(e_{n-1-i}\), the determinant is a linear combination of
\(h(e_j,-)\) for \(j\le a\), vanishes on the first \(a\) vectors,
and is nonzero on \(e_a\). Thus it is proportional to \(h(v_a,-)\).
This scales each column of \eqref{eq:columns} by a nonzero scalar.

For \(\Delta\) take the determinant in \eqref{eq:columns} using
\(\widetilde W\), with the \(n\) diagonal columns in order, then the
edges in order except \(01\), and then the pairs
\((a,a+2)\), \(0\le a<c_n-2n+2\), in order. In dimension eight
take \(0\ne z\in\F_{p^2}\) with \(\bar z=-z\). In odd characteristic
\(z\notin\F_p\), so \(z^2\ne1\). The table uses \eqref{eq:moment} and \eqref{eq:border}
before reduction modulo \(p\).
\begin{center}
\begin{tabular}{@{}cllr@{}}
\toprule
\(n\)& \((\mu_0,\ldots,\mu_{n-1})\)& \((D_0,\ldots,D_{n-1})\)&\(\Delta\)\\
\midrule
2 & \(1,1\) & \(1,-1\)& \(-1\)\\
3 & \(1,0,1\) & \(1,1,-1\)& \(-1\)\\
4 & \(1,0,1,1\) & \(1,1,-2,1\)& \(-8\)\\
5 & \(1,0,1,0,-1\) & \(1,1,-2,2,-1\)& \(64\)\\
6 & \(1,0,1,1,0,1\) & \(1,1,-2,2,-1,-1\)& \(128\)\\
7 & \(1,1,0,-1,0,1,-1\) & \(1,-1,-1,1,-2,-1,1\)& \(-16\)\\
8 & \(1,0,1,z,0,1,-1,1\)& see \eqref{eq:det8}& see \eqref{eq:det8}\\
\bottomrule
\end{tabular}
\end{center}
\begin{equation}\label{eq:det8}
\begin{aligned}
 (D_0,\ldots,D_7)&=(1,1,z^2-1,z^4-z^2,-4z^2,z^2,-1,1),\\
 \Delta&=-2048z^{32}(z^2-1)^{10}.
\end{aligned}
\end{equation}
These identities can be checked entirely over the integers. For
\eqref{eq:det8} use \(z,-z,z,-z\) in order down the antidiagonal
\(i+j=3\) of \(G\). Only four rows involve \(z\), so every entry
of \(\widetilde W\) has degree at most four. Formula~\eqref{eq:columns}
then gives degree at most \(8\cdot20=160\) for \(\Delta\).
Evaluation on the integers from \(-80\) to \(80\) inclusive suffices
to verify both identities. The ancillary file \texttt{anc/verify.py}
does this by fraction-free elimination. All the displayed \(D_a\)
and \(\Delta\) are nonzero on reduction with the indicated choices.
This verifies \eqref{eq:rank} since \(H_2=H_*\) for a path.
The first two rows work in characteristic two as well.

\subsection{Characteristic two}

Write \(0,1,2,3\) for \(0,1,\omega,\omega+1\) in \(\F_4\), where
\(\omega^2=\omega+1\). We use the path with increasing labels except
in dimensions five and seven. There the ordered edges are
\[
 \begin{array}{c|l}
 5&01,\ 02,\ 03,\ 34\\
 7&01,\ 02,\ 23,\ 04,\ 45,\ 56 .
 \end{array}
\]
Both trees have their trivalent vertex at \(0\). In the next table,
each string in the second column is a row of \(W\), read left to
right and then down. The last two columns specify \(M\) by the
diagonal and the edge entries, in order. All other entries are zero
apart from the symmetric copies.
\begin{center}
\begin{tabular}{@{}clll@{}}
\toprule
 \(n\)&Rows of \(W\)&Diagonal&Edges\\
\midrule
4&\texttt{1111 0110 1100 1000}&\texttt{1001}&\texttt{111}\\
5&\texttt{11101 03211 00121 11000 10000}&\texttt{12310}&\texttt{2311}\\
6&\texttt{222321 033210 113100}&\texttt{103012}&\texttt{11111}\\
 &\texttt{011000 110000 100000}&&\\
7&\texttt{1111101 0302011 0030211 0002210}&\texttt{1213110}&\texttt{223111}\\
 &\texttt{1010000 1100000 1000000}&&\\
8&\texttt{20233101 03313110 20022100 13201000}&\texttt{01223310}&\texttt{1111111}\\
 &\texttt{11210000 11100000 01000000 10000000}&&\\
\bottomrule
\end{tabular}
\end{center}
Here is a check using just matrix multiplication and small determinants.
In \(\bar W W^\tr\) the entries with \(i+j<n-1\) vanish.
In \(R=WMW^\tr\) the entries with \(i+j<n\) vanish.
The string in the third column below lists \(R_{i,n-i}\) for
\(1\le i<n\). Thus the first row and column of \(R\) are zero and
the remaining block has nonzero antidiagonal and zeros above it,
giving rank \(n-1\).

For the last determinant take all diagonal columns of
\eqref{eq:columns}, the first \(b\) edge columns, and the indicated
distance-two columns in order.
\begin{center}
\begin{tabular}{@{}cccclc@{}}
\toprule
\(n\)&\(\det W\)& \(R_{i,n-i}\)& \(b\)&Distance-two pairs&Determinant\\
\midrule
4&1&\texttt{111}&1&\(02\)&1\\
5&1&\texttt{1111}&3&\(04\)&2\\
6&1&\texttt{32323}&3&\(02,13,24\)&3\\
7&3&\texttt{133331}&5&\(03,05,46,12\)&2\\
8&1&\texttt{3232323}&6&\(02,13,24,35,46,57\)&3\\
\bottomrule
\end{tabular}
\end{center}
Only the pair \(12\) in dimension seven uses a trivalent middle
vertex among the selected columns. Hence at least \(c_n-1\) of the
independent columns belong to \(L(H_2)\), proving \eqref{eq:rank}.
The same ancillary file checks these tables over \(\F_4\).

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The preceding constructions verify \eqref{eq:matrix} and
\eqref{eq:rank} in every characteristic. Proposition~\ref{prop:lift}
gives components with the indicated specializations and generic
\(a\)-number one. The dimensions are
\[
\begin{array}{c|rrrrrrr}
 n &2&3&4&5&6&7&8\\ \hline
 c_n&2&4&6&9&12&16&20\\
 3n-3-c_n&1&2&3&3&3&2&1 .
\end{array}
\]
In particular these families contain smooth curves over \(k\), by
taking closed points in the nonempty open subsets just obtained.
\end{proof}

\subsection{What the two largest systems determine}

The selected minors say more about \eqref{eq:reduction} than just
solvability. We describe the parameters of this special fibre before
forgetting the labels or identifying isomorphic curves.

\paragraph{Genus seven.}
For odd \(p\) choose \(01\) as the distinguished edge in
\eqref{eq:sub}. The minor \(-16\) uses all twelve remaining diagonal
and edge columns and the four distance-two pairs
\(02,13,24,35\). Thus we may fix the difference of marks on \(E_5\)
arbitrarily away from zero. Its contribution for the pair \(46\)
is now fixed. The sixteen equations determine \(V\) and the values
of the four other functions uniquely. The four independent maps
of degree two give a fibre of length sixteen over each such
difference.

For \(p=2\) take \(56\) as distinguished edge. The three pairs
\(03,05,46\) have middle vertices \(2,4,5\), respectively.
Together with the twelve diagonal and edge columns they give rank
fifteen. The last equation modulo their span is a combination of
the functions on \(E_0\) for the pairs \(12,14,24\), with nonzero
coefficient at \(12\). Its solution set is a curve by
Section~\ref{sec:tree}. Over each point of this curve the other
fifteen equations determine \(V\) and the three bivalent function
values. This accounts for the one free parameter besides the
smoothing parameter in both calculations.

\paragraph{Genus eight.}
For either path calculation with \(n=8\), take \(e\) in
\eqref{eq:sub} to be the omitted edge, \(01\) for odd \(p\) and
\(67\) for \(p=2\). Use the minor in \eqref{eq:det8} for odd \(p\)
and the last minor of the preceding table for \(p=2\). The twenty equations
\eqref{eq:reduction} uniquely determine the fourteen entries of \(V\)
and the six values \(f_{abc}\). This holds for every possible quadratic
term \(B(M)\). Each value has a fibre of length two by
Lemma~\ref{lem:double}, since the polar divisor has degree two.
Thus the special solution scheme has length \(2^6=64\).

In fact the rings \(D/(G)\) from the proof of
Proposition~\ref{prop:lift}, taken over its finitely many closed
solutions, are finite free over \(k[[s]]\) with ranks summing to \(64\).
Lifts of a basis modulo \(s\) generate by successive approximation
and completeness, and \(s\) is a nonzerodivisor. This counts the
labelled local construction with multiplicity. Different choices
can represent isomorphic curves.

\clearpage
\section{Other Newton polygons}\label{sec:np}

It is useful to distinguish this problem from prescribing the
\(p\)-rank alone. The generic polygon at fixed \(p\)-rank, and
certain polygons obtained by adding one or two supersingular
elliptic polygons to it, are treated in \cite[Theorem 1 and
Corollary 16]{Long}. Here we start at the supersingular polygon
and pass to all polygons below it. The argument is independent
of those results.

For a polygon \(\xi\) write \(W_\xi\) for the reduced closed locus
in abelian moduli with polygon on or above \(\xi\). We use two
properties of Oort's theorem \cite[(3.3)--(3.5)]{Oort}, also stated
in \cite[Theorem 5.19 and Corollary 5.20]{CO}. At a point
of \(a\)-number at most one, the \(W_\xi\) through it are given
simultaneously by linear equations in suitable formal coordinates,
with codimensions \(c(\xi)\). A strict increase of the polygon
strictly increases the codimension. Indeed the higher polygon cuts
out a proper linear subspace, since the generic polygon on each
\(W_\xi\) in these coordinates is \(\xi\).

\begin{proof}[Proof of Corollary~\ref{cor:np}]
First let \(2\le n\le8\). On the supersingular component just
constructed choose a closed point of \(a\)-number one lying on no
other component. In the regular completed local ring of \(\M_n\)
there, the pullbacks of the \(c_n\) linear equations of
\(W_{\ssg_n}\) have height \(c_n\). They form part of a system of
parameters. For any symmetric polygon \(\eta\) in dimension \(n\),
\(W_\eta\) contains \(W_{\ssg_n}\). Extend a basis of its linear
equations to a basis for the equations of \(W_{\ssg_n}\). The same
height argument applies after this invertible change of generators.
Hence the pullback of \(W_\eta\) has pure codimension \(c(\eta)\)
locally. The finitely many strictly higher polygons give larger
codimensions. Removing them leaves the desired exact stratum,
generically of \(a\)-number at most one by semicontinuity.
These dimension statements pass to the local rings before completion
by faithful flatness and preservation of dimension under completion.

For a general polygon of \(p\)-rank \(f\), remove \(f\) ordinary
pairs \(0,1\), leaving dimension \(n=g-f\le8\). The case \(n=1\)
starts at a supersingular elliptic curve in \(\M_{1,1}\), of
codimension one there. For \(n=0\) one can smooth a tree of ordinary
elliptic curves, since ordinarity is open.

We recall the ordinary-dimension induction of Pries
\cite[Theorem 6.4]{PriesCurrent}, \cite[Theorem 6.23]{PriesSurvey},
keeping track of the \(a\)-number. Suppose a nonordinary polygon
\(\eta\) has been realized with the indicated codimension and generic
\(a\)-number one. Choose such a closed point off the other components
of its stratum and attach an ordinary elliptic curve at one point.
The product has \(a\)-number one and polygon
\(\eta'=\eta\oplus\ord_1\), where \(\ord_1\) is one ordinary pair.
Formula~\eqref{eq:codim} gives \(c(\eta')=c(\eta)\).
Near this point we can exclude all polygons strictly above
\(\eta'\) within \(W_{\eta'}\). On the separating boundary the
remaining condition is set-theoretically the original one on the
first factor, since the second stays ordinary and the marks are free.
For two elliptic components one uses their pointed moduli.

The pullbacks of the \(c(\eta')\) equations of \(W_{\eta'}\) and
the node parameter thus have height \(c(\eta')+1\) in the regular
local deformation ring. They form a regular sequence in that order.
It follows that the locus has a component of codimension
\(c(\eta')\) leaving the boundary. Its generic curve has the exact
polygon and \(a\)-number one, since a nonordinary abelian variety
has positive \(a\)-number. Iterating proves the corollary.
\end{proof}

\paragraph{Verification and authorship.}
The integer and finite-field computations in Section~\ref{sec:certs}
can be reproduced with \texttt{python3 anc/verify.py} using Python
3.10 or later with assertions enabled. They check the finite data
only. OpenAI Codex generated the arguments and text and assisted
with the literature search and checks. No part of this contribution
has been checked and understood by a human. The contributor is
\href{https://orcid.org/0009-0002-7614-381X}{Christopher D. Long
(ORCID 0009-0002-7614-381X)}.

\end{document}